\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype,xcolor,hyperref,bookmark}
\definecolor{linkblue}{RGB}{24,65,112}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,
 urlcolor=linkblue,pdftitle={Deligne's weight theorem via the e\~ne product},
 pdfauthor={Antoine-Auguste Le Blanc and Maurice Lenoir},
 pdfsubject={Version 4: the Weil II weight theorem, ene amplification, and Kummer boundary filtrations}}
\newcommand{\Q}{\overline{\mathbf Q}_{\ell}}
\newcommand{\F}{\mathbf F}
\newcommand{\A}{\mathbf A}
\newcommand{\PP}{\mathbf P}
\newcommand{\Z}{\mathbf Z}
\newcommand{\LL}{\mathcal L}
\newcommand{\B}{\mathcal B}
\newcommand{\K}{\mathcal K}
\newcommand{\eps}{\epsilon}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\Sym}{Sym}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\@settitle}{\begin{center}%
  \fontsize{18}{22}\selectfont\bfseries\@title\par
  \end{center}}
\makeatother

\title{Deligne's weight theorem via the e\~ne product}
\author{Antoine-Auguste Le Blanc}
\author{Maurice Lenoir}
\thanks{Email (Le Blanc): \href{mailto:leblanc.antoine.auguste@gmail.com}{\texttt{leblanc.antoine.auguste@gmail.com}}.}
\thanks{Author ID (Le Blanc): \texttt{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}.}
\thanks{Email (Lenoir): \href{mailto:lenoir.maurice@mailo.com}{\texttt{lenoir.maurice@mailo.com}}.}
\thanks{Author ID (Lenoir): \texttt{edc13ba5d94c199bea3f5e350919c11c9c9110467e61fb41fa96317b835d11d3}.}
\date{28 December 2026}

\begin{document}
\begin{abstract}
We extend Le Blanc's e\~ne amplification method for the Weil conjecture
to Deligne's theorem on the weights of direct images with compact
support. A quadratic graph construction and a finite Fourier estimate
give the optimal curve bound for lisse coefficients. Exterior powers
determine the weights of inertia invariants, and symmetric powers of
a Kummer extension realize them in a filtration by constructible
subsheaves. Localization and Leray complete the proof.
\end{abstract}
\maketitle

\section{The theorem and the amplification method}\label{sec:statement}

Fix a prime $\ell$. We use constructible $\Q$-sheaves in the adic
category, defined over finite extensions of $\mathbf Q_\ell$.
At a closed point $x$ of a scheme of finite type
over $\Z[1/\ell]$, put $Q_x=\#\kappa(x)$ and let $F_x$ be geometric
Frobenius; it acts on $\Q(1)$ by $Q_x^{-1}$.
A sheaf is \emph{punctually pure of weight $b$} if its Frobenius
eigenvalues at every closed point are algebraic over $\mathbf Q$
and all their complex conjugates have modulus $Q_x^{b/2}$.
It is \emph{mixed of weights $\le n$} if it has a finite filtration
by subsheaves whose quotients are punctually pure of integral weights
$\le n$. No ordering of the weights is required.

\begin{theorem}[Deligne {\cite[Theorem~(3.3.1)]{DeligneII}}]\label{thm:main}
Let $f:X\to Y$ be a separated morphism of finite type between
schemes of finite type over $\Z[1/\ell]$. If $\mathcal F$ is mixed
of weights $\le n$, then $R^if_!\mathcal F$ is mixed of weights
$\le n+i$ for every $i\ge0$.
\end{theorem}

The e\~ne amplification used here comes from Le Blanc's proof of the
Weil conjecture \cite[Sections~2--5]{LeBlancWeil}. We extend its
quadratic graph and Fourier construction from constant coefficients
to lisse sheaves, then construct the boundary filtration by Kummer
augmentation maps. For a smooth proper variety over a finite field,
the constant sheaf and Poincar\'e duality recover the purity theorem
of \cite{LeBlancWeil}.

We use finiteness, localization, duality, purity for smooth divisors,
base change, K\"unneth, Artin vanishing, and the trace formula
\cite{SGA45,Milne}. Deligne's general-hyperplane comparison is used
in the precise form of \cite[Appendix~A, Lemma~A.3]{Katz}.
None of these inputs is a Frobenius-weight theorem.

\section{E\~ne squares and amplification}\label{sec:ene}

Fix an arbitrary embedding $\iota:\Q\hookrightarrow\mathbf C$.
For an automorphism $A$, write after applying $\iota$
\[
P_A(T)=\det(1-TA)=\prod_i(1-\alpha_iT),\qquad
\rho(P_A)=\max_i|\alpha_i|,\qquad \rho(1)=0.
\]
The P\'erez-Marco e\~ne product \cite{PerezMarcoEne} satisfies
\[
\prod_i(1-\alpha_iT)\star\prod_j(1-\beta_jT)
=\prod_{i,j}(1-\alpha_i\beta_jT)=P_{A\otimes B}(T).
\]
Inversion identifies the e\~ne product with multiplication in the
big Witt ring \cite{Almkvist,BarskyPerezMarcoRamis}. With
$w_k(P)=[T^k](-TP'/P)$, triangularization gives
\begin{equation}\label{eq:ene-identities}
\begin{gathered}
w_k(P_A)=\Tr(A^k),\qquad w_k(P\star R)=w_k(P)w_k(R),\\
\rho(P_A^{\star a})=\rho(P_A)^a,\qquad
\rho(P_{A^e})=\rho(P_A)^e.
\end{gathered}
\end{equation}
An equivariant injection gives divisibility of characteristic
polynomials.

\begin{lemma}[E\~ne amplification {\cite[Lemma~2.1]{LeBlancWeil}}]
\label{lem:amplification}
If $|\Tr(A^k)|\le CR^k$ for every $k\ge1$, with $R>0$ and $C$
independent of $k$, then $\rho(P_A)\le R$.
More generally, fix $q>1$ and real numbers $\gamma,\beta$.
Suppose that, for arbitrarily large integers $a$, there are integers
$e_a\ge1$, automorphisms $B_a$, and constants $C_a>0$ such that
\begin{equation}\label{eq:amplification-hypotheses}
P_{A^{e_a}}^{\star a}\mid P_{B_a},\qquad
|\Tr(B_a^k)|\le C_a q^{e_a k(a\gamma+\beta)}
\quad(k\ge1).
\end{equation}
Here $C_a$ is independent of $k$. Then $\rho(P_A)\le q^\gamma$.
\end{lemma}
\begin{proof}
For $\rho=\rho(P_A)>0$, the conjugate e\~ne square gives
$w_k(P_A\star\overline{P_A})=|\Tr(A^k)|^2$ and
\[
\lim_{N\to\infty}\frac1N\sum_{k=1}^{N}
\rho^{-2k}|\Tr(A^k)|^2
=\sum_{|\lambda|=\rho}m_\lambda^2>0,
\]
where $m_\lambda$ is the algebraic multiplicity of a distinct
eigenvalue. This follows by averaging geometric series: only pairs
of equal eigenvalues of modulus $\rho$ survive. A bound with
$R<\rho$ makes the limit zero. The case $\rho=0$ is immediate.
Applying this result to $B_a$ gives
\[
\rho(P_A)^{ae_a}\le\rho(P_{B_a})
\le q^{e_a(a\gamma+\beta)},\qquad
\rho(P_A)\le q^{\gamma+\beta/a}.
\]
Let $a\to\infty$.
\end{proof}

\section{The curve estimate}\label{sec:curve}

All cohomology over a finite field is taken after extension to its
algebraic closure. We first give the lisse-coefficient version of
\cite[Lemma~3.1]{LeBlancWeil}.

\begin{lemma}[Concentration]\label{lem:concentration}
Let $S$ be smooth affine of pure dimension $d\ge1$ over an
algebraically closed field of characteristic different from $\ell$.
Let $K$ be lisse on $S$, and fix an immersion $u:S\hookrightarrow\PP^A$.
For a general hyperplane $H$, its inverse image $Z$ is smooth.
Writing $j:S-Z\hookrightarrow S$ and
$B^h=H_c^h(S,Rj_*j^*K)$, one has
\[
B^h=0\quad(h\ne d),\qquad H_c^d(S,K)\hookrightarrow B^d.
\]
These maps are Frobenius equivariant when the data are defined
over a finite field.
\end{lemma}
\begin{proof}
For $i:Z\hookrightarrow S$, smooth-divisor purity gives
\begin{equation}\label{eq:purity}
i_*i^*K(-1)[-2]\longrightarrow K
\longrightarrow Rj_*j^*K\longrightarrow .
\end{equation}
Artin vanishing and duality give compact-support vanishing below
$d$ on $S$ and below $d-1$ on $Z$. The long exact sequence yields
the injection and $B^h=0$ for $h<d$.

Put $v:\PP^A-H\hookrightarrow\PP^A$ and
$g:S-Z\to\PP^A-H$. The Verdier-dual form of Deligne's comparison
\cite[Appendix~A, Lemma~A.3]{Katz} gives, for general $H$,
\[
Ru_!Rj_*j^*K\simeq Rv_*Rg_!j^*K,\qquad
B^h=H^h(\PP^A-H,g_!j^*K).
\]
Here $g$ is an immersion, so $g_!$ is exact. The closure of its
support is affine of dimension at most $d$. Artin vanishing on
that closure \cite[Tag~0F0X]{Stacks} gives $B^h=0$ for $h>d$.
Intersect the comparison open with the usual smooth-hyperplane
open. Naturality gives Frobenius equivariance.
\end{proof}

\begin{proposition}[Curve bound]\label{prop:curve}
Let $U/\F_q$ be smooth affine of pure dimension one and let
$\LL$ be lisse and punctually pure of weight $b$. Every eigenvalue
of $F_q$ on $H_c^1(U,\LL)$ has $\iota$-modulus at most
$q^{(b+1)/2}$.
\end{proposition}
\begin{proof}
We use the quadratic-chain construction of
\cite[Sections~4--5]{LeBlancWeil} with coefficients.
Choose a finite map $\pi:U\to\A^1$ and a closed immersion
$\eta:U\hookrightarrow\A^N$ having $\pi$ as a coordinate.
Let $M$ bound the number of geometric points in a fibre of $\pi$
and let $r$ bound the rank of $\LL$.
For $a\ge2$ put $S=U^a$, $K=\LL^{\boxtimes a}$, and
\[
\Gamma_a(x)=\sum_{j<a}\pi(x_j)\pi(x_{j+1}).
\]
Embed $S$ by $(\eta(x_1),\ldots,\eta(x_a),\Gamma_a)$.
Hyperplanes with nonzero last coefficient have equations
\[
P(x)=\Gamma_a(x)+\sum_{j=1}^aL_j(\eta(x_j))+c=0.
\]
This chart meets the good open of Lemma~\ref{lem:concentration}.
For each $a$, fix such a section $Z$ over $\F_{q_a}$, where
$q_a=q^{e_a}$, before varying any trace power.
With $j:S-Z\hookrightarrow S$, concentration and K\"unneth give
\begin{equation}\label{eq:tensor-injection}
H_c^1(U,\LL)^{\otimes a}\simeq H_c^a(S,K)
\hookrightarrow H_c^a(S,Rj_*j^*K)=:W_a.
\end{equation}
Indeed, $H_c^0(U,\LL)=0$.

For $Q=q_a^k$ and $x\in U(\F_Q)$, put
$t(x)=\iota\Tr(F_Q\mid\LL_{\bar x})$; then
$|t(x)|\le rQ^{b/2}$.
Taking traces in~\eqref{eq:purity} and using concentration gives
\begin{equation}\label{eq:trace-identity}
(-1)^a\iota\Tr(F_{q_a}^k\mid W_a)
=\sum_{x\in U^a(\F_Q)}
\bigl(1-Q\mathbf1_{P(x)=0}\bigr)\prod_jt(x_j).
\end{equation}
The factor $Q$ is the twist $(-1)$.
For a nontrivial additive character $\psi$ of $\F_Q$,
$1-Q\mathbf1_{P=0}=-\sum_{h\ne0}\psi(hP)$.
For fixed $h\ne0$, set
\[
A_j(u)=\sum_{\pi(x)=u}t(x)\psi(hL_j(\eta(x))),
\qquad u\in\F_Q,\quad x\in U(\F_Q).
\]
Grouping by the fibres of $\pi$ gives, up to $\psi(hc)$, the sum
\[
\sum_{u_1,\ldots,u_a\in\F_Q}
\prod_j A_j(u_j)\,
\psi\!\left(h\sum_{j<a}u_ju_{j+1}\right).
\]
The Fourier matrix $(\psi(huv))_{u,v}$ has Euclidean operator norm
$\sqrt Q$, and $\|A_j\|_\infty\le MrQ^{b/2}$.
Its $a-1$ occurrences, the two end-vector norms
$\|A_j\|_2\le\sqrt Q\|A_j\|_\infty$, and the intermediate
diagonal operators give the bound
$(Mr)^aQ^{(a(b+1)+1)/2}$; this is the Fourier-chain estimate
of \cite[Lemma~2.2]{LeBlancWeil}.
Summing over the $Q-1$ nonzero $h$ yields
\begin{equation}\label{eq:trace-bound}
|\iota\Tr(F_{q_a}^k\mid W_a)|
\le(Mr)^a q^{e_a k(a(b+1)+3)/2}.
\end{equation}
Equations~\eqref{eq:tensor-injection}--\eqref{eq:trace-bound}
satisfy Lemma~\ref{lem:amplification} with
$A=F_q\mid H_c^1(U,\LL)$, $B_a=F_{q_a}\mid W_a$,
$\gamma=(b+1)/2$, $\beta=3/2$, and $C_a=(Mr)^a$.
\end{proof}

\section{Curve duality and boundary weights}\label{sec:boundary}

Let $j:U\hookrightarrow C$ be a dense affine open in a smooth
projective curve, let $D=C-U$, and put $B=(j_*\LL)|_D$.
Here and below $j_*$ is ordinary direct image.
The boundary sequence gives
\begin{equation}\label{eq:curve-sequence}
H^0(C,j_*\LL)\longrightarrow H^0(D,B)
\longrightarrow H_c^1(U,\LL)
\longrightarrow H^1(C,j_*\LL)\longrightarrow0.
\end{equation}

\subsection*{Middle-extension purity}
Leray embeds $H^1(C,j_*\LL)$ into $H^1(U,\LL)$, identifying it with
the image of $H_c^1(U,\LL)\to H^1(U,\LL)$.
Poincar\'e duality identifies its dual with
$H^1(C,j_*(\LL^\vee(1)))$
\cite[Dualit\'e, (1.3) and (2.1)]{SGA45}.
Applying Proposition~\ref{prop:curve} to $\LL$ and $\LL^\vee(1)$,
of weights $b$ and $-b-2$, gives for each eigenvalue $\alpha$
\[
|\iota\alpha|\le q^{(b+1)/2},\qquad
|\iota\alpha^{-1}|\le q^{-(b+1)/2}.
\]
Thus $H^1(C,j_*\LL)$ is pure of weight $b+1$.
In degree zero, evaluation at one point of each geometric component
of $U$, after a finite extension, gives purity of weight $b$.
Since $H^2(C,j_*\LL)=H_c^2(U,\LL)$ is dual to
$H^0(U,\LL^\vee(1))$, degree two has weight $b+2$.
These equalities hold for every abstract embedding. A transcendental
eigenvalue could be assigned a transcendental complex image of a
different modulus by extending a transcendence basis. Hence the
eigenvalues are algebraic and the asserted weights hold for every
conjugate.

\subsection*{Boundary amplification}
For a boundary point $s$, pass to $\kappa(s)=\F_Q$ and let
$V=\LL_{\bar\eta_s}$ and $I$ be inertia.
For any pure lisse sheaf $\mathcal G$ of weight $w$,
\eqref{eq:curve-sequence} and the degree-zero and degree-one bounds give
$\rho(F_s\mid\mathcal G_{\bar\eta_s}^I)\le Q^{(w+1)/2}$.
Use the natural inclusion
$(V^I)^{\otimes m}\hookrightarrow(V^{\otimes m})^I$ and apply this
bound to $\LL^{\otimes m}$. By~\eqref{eq:ene-identities},
\[
\rho(F_s\mid V^I)^m\le Q^{(mb+1)/2}.
\]
Taking $m$th roots and letting $m\to\infty$ gives
\begin{equation}\label{eq:invariant-bound}
\rho(F_s\mid V^I)\le Q^{b/2}.
\end{equation}

\subsection*{Terminal weights}
Choose a lift $F$ of geometric Frobenius and a tame coordinate
$\tau_\ell:I\to\Z_\ell(1)$, and put
$H=\ker\tau_\ell$. By the inertia structure
\cite[Tag~0BUA]{Stacks}, $H$ is pro-prime-to-$\ell$.
Its image on $V$ is finite: the compact inertia image preserves
a lattice over a finite coefficient field, whose automorphism
group has an open pro-$\ell$ subgroup.
Averaging splits off $V^H$ compatibly with Frobenius.
If $T$ is the tame generator on $V^H$, its generalized
$1$-eigenspace $W$ and the sum of the other primary summands are
Frobenius stable, since $FTF^{-1}=T^{Q^{-1}}$.
The dual construction gives $W^\vee$. On $W$,
\[
N=\log T,\qquad FNF^{-1}=Q^{-1}N,\qquad V^I=\ker N.
\]
The same relation holds for $F_{\rm ss}$, the semisimple part of
$F$: for $N\ne0$, $N$ is an eigenvector of $\operatorname{Ad}F$,
and for $N=0$ the relation is immediate.
Choose an $F_{\rm ss}$-homogeneous Jordan decomposition for $N$:
one lifts eigenbases of
$\ker N^h/(\ker N^{h-1}+N\ker N^{h+1})$.

For a block of length $r+1$, let $\alpha$ be its terminal
eigenvalue. The eigenvalues along the block are
$\alpha,\alpha Q,\ldots,\alpha Q^r$, so its exterior determinant is
\[
\delta=\alpha^{r+1}Q^{r(r+1)/2}.
\]
Its exterior vector is inertia invariant, because each term
of its image under the induced logarithm has a repeated or zero
factor. The dual block gives an invariant exterior vector of
eigenvalue $\delta^{-1}$.
These occur in the spectra of $F$ on the respective invariant
spaces: on every $F$-stable subspace, $F$ and $F_{\rm ss}$ have
the same eigenvalues. Apply~\eqref{eq:invariant-bound} to
$\bigwedge^{r+1}\LL$ and $\bigwedge^{r+1}\LL^\vee$:
\[
|\iota\delta|\le Q^{(r+1)b/2},\qquad
|\iota\delta^{-1}|\le Q^{-(r+1)b/2}.
\]
It follows directly that $|\iota\alpha|=Q^{(b-r)/2}$.

Put $B_r=\ker N\cap\im N^r$. These spaces are $F$-stable, and
$B_r/B_{r+1}$ retains the terminal lines of blocks of length exactly
$r+1$. The preceding calculation, for every embedding, proves
\begin{equation}\label{eq:local-weights}
B_r/B_{r+1}\ \text{is pure of weight }b-r.
\end{equation}

\section{Kummer augmentation images}\label{sec:kummer}

Let $t$ be a unit on $U$ of nonzero order $m$ at $s$.
Kummer theory \cite[Tag~03PL]{Stacks} gives a lisse extension
\[
0\longrightarrow\Q(1)\longrightarrow\K(t)
\xrightarrow{\eps}\Q\longrightarrow0.
\]
Set $\K_r=\Sym^r\K(t)$ and $\eps_r=\Sym^r\eps$, with $\K_0=\Q$.
The same notation denotes local generic stalks.

\begin{lemma}\label{lem:kummer}
In the notation of Section~\ref{sec:boundary},
\begin{equation}\label{eq:kummer-image}
\im\!\left((V\otimes\K_r)^I
\xrightarrow{\,1\otimes\eps_r\,}V^I\right)
=B_r=\ker N\cap\im N^r.
\end{equation}
\end{lemma}
\begin{proof}
The local Kummer cocycle is $m\tau_\ell$: a unit in the strict
henselization admits compatible $\ell^a$th roots.
Thus $H$ acts trivially on $\K_r$, and only $W$ contributes to
the invariants, since the other tame eigenvalues differ from $1$.
Let $J$ be the tame logarithm on $\K_r$. If $e_0$ is the $r$th
power of a lift of $1$, then $e_j=J^je_0$ ($0\le j\le r$)
is a basis; the successive monomial coefficients are
$m^jr!/(r-j)!\ne0$. Also $Je_r=0$ and
$\eps_r(e_j)=\delta_{0j}$.
The tensor logarithm is $N\otimes1+1\otimes J$, so
$\sum_jv_j\otimes e_j$ is invariant exactly when
\[
Nv_0=0,\qquad Nv_j=-v_{j-1}\quad(1\le j\le r).
\]
Its image is $v_0=(-N)^rv_r\in\ker N\cap\im N^r$.
Conversely, if $v_0=(-N)^rw$ and $Nv_0=0$, then
$v_j=(-N)^{r-j}w$ gives an invariant lift.
\end{proof}

\section{Relative direct images}\label{sec:relative}

\subsection*{Generic base change}
Let $u:S\to P$ be a morphism of finite type over an integral base
of finite type over $\Z[1/\ell]$.
For a finite list of the coefficient complexes used here,
formation of $Ru_*$ commutes with base change over a common dense
open subset of the base
\cite[Th. finitude, Theorem~1.9]{SGA45}.
For adic coefficients choose flat constructible
$\mathcal O_E$-lattices, including extensions by zero.
The open obtained modulo a uniformizer $\varpi$ works at every
level by induction on the exact sequences
\[
0\to\Lambda/\varpi^{m-1}\xrightarrow{\varpi}\Lambda/\varpi^m
\to\Lambda/\varpi\to0.
\]
The derived reductions then give the comparison in the adic
category; finally invert $\varpi$.

\subsection*{The relative line}
Let $Y$ be integral affine of finite type over $\Z[1/\ell]$ and
let $P\in\mathcal O(Y)[x]$ be monic of positive degree. Put
\[
U=\A^1_Y-V(P)\xrightarrow{j}\PP^1_Y\xrightarrow{\bar f}Y,
\qquad D=V(P)\cup\{\infty\}.
\]
Write $i:D\hookrightarrow\PP^1_Y$, $f=\bar f j$, and $g=\bar f i$.
Let $\LL$ be lisse of rank $d$ and punctually pure of weight $b$
on $U$.
The unit $t=P(x)$ has nonzero order at every boundary point of
every fibre, including infinity. Use its Kummer system and shrink
$Y$ so that base change holds simultaneously for
$j_*(\LL\otimes\K_r)$, $0\le r\le d$.
On $D$ define
\[
\B=i^*j_*\LL,\qquad
\B_r=\im\!\left(i^*j_*(\LL\otimes\K_r)
\xrightarrow{\,1\otimes\eps_r\,}\B\right).
\]
Symmetric contraction by $\eps$, divided by $r+1$, gives a map
$\K_{r+1}\to\K_r$ compatible with augmentations, so
$\B_{r+1}\subseteq\B_r$.
Exactness of inverse image and generic base change identify
these images on every fibre with~\eqref{eq:kummer-image}.
Thus~\eqref{eq:local-weights} gives
\begin{equation}\label{eq:relative-filtration}
\B=\B_0\supseteq\cdots\supseteq\B_d=0,\qquad
\B_r/\B_{r+1}\text{ punctually pure of weight }b-r.
\end{equation}
Here $N^d=0$ on each fibre; constructibility and the Jacobson
property of $D$ allow vanishing to be checked at closed points.

Put $\mathcal A^h=R^h\bar f_*j_*\LL$.
Proper base change and Section~\ref{sec:boundary} show that
$\mathcal A^h$ is punctually pure of weight $b+h$.
The finite map $g$ has exact direct image and preserves weights:
on a Frobenius orbit of length $a$ in a geometric fibre, $F^a$
acts as the residue-field Frobenius.
The sequence $0\to j_!\LL\to j_*\LL\to i_*\B\to0$ gives
\[
\begin{gathered}
0\to R^0f_!\LL\to\mathcal A^0\to g_*\B
\to R^1f_!\LL\to\mathcal A^1\to0,\\
R^2f_!\LL\simeq\mathcal A^2.
\end{gathered}
\]
The images of $g_*\B_r$ for $r=d,d-1,\ldots,0$ filter the kernel of
$R^1f_!\LL\to\mathcal A^1$.
Their successive quotients are quotients of pure sheaves of weights
$b-r$. Appending $R^1f_!\LL$ adds the quotient $\mathcal A^1$,
pure of weight $b+1$.
This proves the required mixedness in degree one.
Degrees zero and two follow from the same sequence, and higher
degrees vanish.

\subsection*{Completion of the proof}
Mixed sheaves of weights $\le n$ are closed under subquotients
and extensions, by induced and inverse-image filtrations.
The coefficient long exact sequence and the open--closed sequence
$0\to k_!k^*E\to E\to l_*l^*E\to0$ therefore allow finite
stratifications of source and base; here $k$ is open and $l$
is its closed complement. Both extensions by zero preserve
weights, and base change for $Rf_!$ identifies the restricted
direct images.

For $\A^1_Y\to Y$, Noetherian induction reduces to a dense open
subset of integral affine $Y$, and a coefficient filtration reduces
to a punctually pure sheaf of weight $b$.
Choose a constructible $\mathcal O_E$-lattice for the coefficient
sheaf. Finite lisse stratification \cite[Tag~09BU]{Stacks} gives a
dense open $W\subset\A^1_Y$ on which all its adic reductions are
locally constant. The complement of $W$ meets the generic line in
finitely many points. Choose a monic polynomial $P$ vanishing there,
add the point $0$ if necessary, and spread it out.
The image of $(\A^1_Y\setminus W)\setminus V(P)$ in $Y$ is
constructible and misses the generic point; after shrinking $Y$,
it is empty. Thus the coefficient sheaf is lisse on
$\A^1_Y\setminus V(P)$, and the removed part is finite over $Y$.
The relative-line argument and the finite-morphism case therefore
prove the assertion for one projection.

On affine source and base strata, $f$ factors as a closed immersion
into $\A^m_Y$ followed by $m$ line projections.
For a composite $f=uv$, Leray gives
\[
R^au_!R^cv_!\mathcal F\Longrightarrow R^{a+c}f_!\mathcal F.
\]
The second-page terms of total degree $i$ are mixed of weights
$\le n+i$. The same holds for their subquotients and extensions,
hence for the abutment. This proves Theorem~\ref{thm:main}.
\hfill$\square$

\section{Classical inputs and techniques avoided}\label{sec:inputs}

The quadratic-chain e\~ne amplification is taken from
Le Blanc \cite[Sections~2--5]{LeBlancWeil} and extended here to
lisse coefficients. Deligne's hyperplane comparison
\cite[Appendix~A]{Katz} supplies the concentration.
The boundary tensor-power argument follows
\cite[(1.8.1)]{DeligneII}, and localization and Leray follow
\cite[(3.3.1), pp.~204--205]{DeligneII}.

The Fourier estimate replaces the pencil and vanishing-cycle
analysis of \cite[Sections~3.1--3.2]{DeligneII}.
Exterior powers prove the local consequence of (1.8.4) needed here,
while Kummer augmentation maps construct the relative boundary
filtration without the tame-cover reduction on p.~205.
The Hadamard--de la Vall\'ee-Poussin method of
\cite[Section~2]{DeligneII} is also absent.
The retained inputs are standard \'{e}tale cohomology, affine
vanishing, generic hyperplane comparison, and Kummer theory.
The argument establishes the boundary filtration after shrinking,
as required by the final Noetherian induction.

\end{document}